\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{25,65,90}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Entropy loss and sharp calibration of analytic Abel coordinates},pdfauthor={Etsuo Kato}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\title{\LARGE\bfseries Entropy loss and sharp calibration\\of analytic Abel coordinates}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We measure the error of a real analytic Abel coordinate for $x\mapsto b^x$, $b>e^{1/e}$, by the relative entropy of a fixed reference phase law with respect to the candidate law. We determine the infimal cost of a prescribed phase displacement. The classical binary envelope remains sharp for uniform distance, oscillation and total variation within the analytic Abel class. It also gives the sharp bound on the change in Bregman divergence per unit of $\ell^1$ distance when both coordinates vary. Fixing the reference strictly improves this bound at every positive loss budget. We identify the small-loss coefficient through standard deviations with an explicit error bound. The ratio of Hessian metrics can still diverge as the loss tends to zero.
\end{abstract}
\section{A fixed reference experiment}\label{sec:1}

Fix $b>e^{1/e}$. Call a real analytic function $S:\mathbb R\to\mathbb R$ admissible if
\[
S(b^x)=S(x)+1,\qquad S(1)=0,\qquad S'(x)>0\quad(x\in\mathbb R).
\]
The normalized Kneser coordinate is admissible~\cite[Theorem D]{KatoAbel}. Fix one admissible $A$. Since $S(0)=-1$, the function $G_S=1+S$ on $[0,1]$ is the distribution function there of a probability measure $\mu_S$ with density $S'$. Write $G=G_A$ and $\mu=\mu_A$. We call $\mu$ the reference phase law.

For the Kneser coordinate,~\cite[Theorem 7.6, equation (7.3)]{KatoBayes} identifies the phase distribution function as $G(x)=1+A(x)$ on $[0,1]$ for $b>e^{1/e}$ and uses~\cite[Theorem D]{KatoAbel} for real analyticity and strict positivity of the derivative. For background see~\cite{Kneser,Trappmann}.

Every real point can be moved into $[0,1]$ by finitely many forward or inverse steps. One exponential step takes negative inputs into $(0,1)$. For $x>1$, repeated base-$b$ logarithms enter $[0,1]$ because $b^y>y$ for all real $y$ (use $\max_{y>0}(\log y)/y=1/e$). Otherwise the decreasing iterates would converge to a fixed point.

For $X\sim\mu$ and $\lambda=\operatorname{Unif}[0,1]$, set
\[
\mathcal L(S)=D_{\mathrm{KL}}(\operatorname{Law}(G_S(X))\Vert\lambda).
\]
Logarithms in entropy formulas are natural. Drawing $X$ from $\mu_S$ would give zero loss for every candidate. Unlike~\cite{KatoMoment,KatoTilt}, we take relative entropy as given and vary the coordinate.

\begin{lemma}[periodic reduction]\label{th:1}
The map $\phi=G_S\circ G^{-1}$ on $[0,1]$ extends to a real analytic lift satisfying
\[
\phi(0)=0,\qquad\phi(u+1)=\phi(u)+1,\qquad\phi'>0.
\]
Then $S=\phi\circ A$ on $\mathbb R$. Conversely every real analytic lift satisfying these three conditions gives an admissible $S$. Moreover,
\begin{equation}\label{eq:1}
\mathcal L(S)=D_{\mathrm{KL}}(\mu\Vert\mu_S)
 =-\int_0^1\log\phi'(u)\,du,\qquad
 \|S-A\|_{\infty,\mathbb R}=\|\phi-\mathrm{id}\|_{\infty,[0,1]}.
\end{equation}
\end{lemma}
\begin{proof}
The analytic inverse of $G$ exists locally at both endpoints. For $x$ near zero, $G(b^x)=G(x)+1$ and $G_S(b^x)=G_S(x)+1$, using the analytic formulas beyond the interval. Thus the endpoint germs match under unit translation. On $[0,1]$ we have $\phi(A(x))=\phi(G(x))-1=S(x)$. The orbit argument above extends the identity to every real $x$. Conversely $S(b^x)=\phi(A(x)+1)=S(x)+1$, $S(1)=\phi(0)=0$ and $S'=\phi'(A)A'>0$. The converse construction is classical~\cite[Introduction]{Trappmann}.

The bijection $G_S$ sends $\mu_S$ to $\lambda$, so invariance of relative entropy under this change of variables gives the first equality. Use $S'/A'=\phi'(G)$ and $u=G(x)$ for the integral. Finally $A([0,1])=[-1,0]$ covers a full period of $\phi-\mathrm{id}$.
\end{proof}

\section{Sharp displacement cost}\label{sec:2}

For $0<p,q<1$ write
\[
d(p,q)=p\log(p/q)+(1-p)\log((1-p)/(1-q)).
\]

\begin{theorem}\label{th:2}
Given $x_0\in(0,1)$, $p=G(x_0)$ and $q\in(0,1)$,
\[
\inf_{G_S(x_0)=q}\mathcal L(S)=d(p,q).
\]
The infimum is attained exactly when $p=q$, in which case $S=A$ is the unique minimizer.
\end{theorem}
\begin{proof}
Put $w=\phi'$. Its integrals on $[0,p]$ and $[p,1]$ are $q$ and $1-q$. Jensen's inequality for $-\log$ on the two intervals gives the bound. Equality requires constancy on each interval, so continuity and normalization force $w=1$.

For sharpness let $w_*$ be periodic with values $q/p$ on $[0,p)$ and $(1-q)/(1-p)$ on $[p,1)$. Convolve on the unit circle with the mean-one Poisson kernel
\[
P_r(u)=\frac{1-r^2}{|1-r e^{2\pi i u}|^2},\qquad 0<r<1.
\]
The real analytic densities $w_r=P_r*w_*$ lie between the two step values and converge to $w_*$ in $L^1$ as $r\uparrow1$ by the approximate identity property. Set
\[
\widetilde w_r=w_r+
 \frac{q-\int_0^p w_r(u)\,du}{\int_0^p h_p(u)\,du}\,h_p,
 \qquad h_p(u)=\cos(2\pi(u-p/2)).
\]
The denominator is $\sin(\pi p)/\pi>0$ and the numerator tends to zero by $L^1$ convergence. The correction has mean zero and enforces the required integral exactly. For $r$ sufficiently near one its uniform norm is less than half the smaller step value. Thus $\widetilde w_r$ is uniformly bounded away from zero in this range. Integrating from zero gives lifts as in Lemma~\ref{th:1}. Since $\log$ is Lipschitz on this common range, their losses converge to $-\int_0^1\log w_*=d(p,q)$.
\end{proof}

\paragraph{Binary likelihood.} The Berk–Jones statistic~\cite{Berk,Jager} takes a supremum of binary divergences with the empirical distribution function in the first argument and the null distribution function in the second. Owen~\cite{Owen} inverts this test to obtain confidence bands. In Theorem~\ref{th:2} the first probability comes from a fixed population law. The approximation above realizes the prescribed second probability exactly while approaching the binary cost.

For bounded $g$ let $\operatorname{osc}g=\sup g-\inf g$. Write
\[
\begin{gathered}D_\infty(S)=\|S-A\|_{\infty,\mathbb R},\quad
 D_{\mathrm{osc}}(S)=\operatorname{osc}_{\mathbb R}(S-A),\\[3pt]
 D_{\mathrm{TV}}(S)=\sup_E|\mu_S(E)-\mu(E)|=\tfrac12\int_0^1|S'(x)-A'(x)|\,dx.\end{gathered}
\]
We suppress the argument $S$ when clear. The supremum is over Borel sets. The first quantity equals the Kolmogorov distance by Lemma~\ref{th:1}. The second is insensitive to additive shifts.

\begin{theorem}[uniform envelope]\label{th:3}
For each $D\in\{D_\infty,D_{\mathrm{osc}},D_{\mathrm{TV}}\}$ and $0<t<1$,
\begin{equation}\label{eq:2}
\inf_{S:\,D(S)\ge t}\mathcal L(S)=V(t)
 :=\min_{0<p<1-t}d(p,p+t).
\end{equation}
The infimum over admissible coordinates is never attained. With $V(0)=0$, $V$ is a continuous strictly increasing bijection from $[0,1)$ onto $[0,\infty)$. The optimal calibration modulus is
\[
\omega_D(\varepsilon):=\sup_{\mathcal L(S)\le\varepsilon}D(S)
 =V^{-1}(\varepsilon)\le\sqrt{\varepsilon/2}
 \qquad(\varepsilon\ge0).
\]
For $\varepsilon>0$ the supremum is not attained. The square-root constant is optimal for all three discrepancies.
\end{theorem}
\begin{proof}
First consider the scalar minimum. For fixed $t$ and $q=p+t$,
\[
\frac{d}{dp}d(p,p+t)=\log\frac{p(1-q)}{q(1-p)}+\frac{t}{q(1-q)}.
\]
At the left endpoint the function tends to $-\log(1-t)$ and its derivative tends to $-\infty$. At the right endpoint the function tends to infinity. The minimum is therefore interior. Since $\partial_q d(p,q)=(q-p)/(q(1-q))$, evaluating at a minimizer for the larger displacement proves strict increase. Joint convexity of $d$ (the log-sum inequality) gives convexity of $V$ by interpolating minimizing pairs, hence continuity in the interior. The bounds
\[
t\log\frac1{1-t}-\log2\le V(t)\le-\log(1-t)
\]
give the endpoint limits. The lower estimate uses binary entropy at most $\log2$, $1-p>t$ and $1-q<1-t$.

Now put $g=S-A$. Its range on $[0,1]$ is its full range by Lemma~\ref{th:1}, and $g(0)=0$. For $0\le s<x\le1$,
\[
g(x)-g(s)=\mu_S((s,x])-\mu((s,x]).
\]
Consequently $D_\infty\le D_{\mathrm{osc}}\le D_{\mathrm{TV}}<1$, the strict inequality following from the positive overlap of the densities.

If $S\ne A$, let $E=\{S'>A'\}\cap[0,1]$, $p=\mu(E)$ and $q=\mu_S(E)$. Then $0<p<q<1$ and $q-p=D_{\mathrm{TV}}$. Jensen's inequality for $-\log(S'/A')$ under $\mu$ on $E$ and its complement gives
\[
\mathcal L(S)>d(p,q)\ge V(D_{\mathrm{TV}}).
\]
Indeed equality in Jensen would make the continuous ratio constant almost everywhere on each piece. Since $\mu$ has full support, the ratio would take at most two values everywhere, hence just one by connectedness. Normalization would give $S=A$. If any of the three discrepancies satisfies $D(S)\ge t>0$, then $D_{\mathrm{TV}}\ge D(S)\ge t$. Monotonicity therefore gives
\[
\mathcal L(S)>V(D_{\mathrm{TV}})\ge V(D(S))\ge V(t).
\]
Conversely, choose a minimizing $p$ in \eqref{eq:2} and apply Theorem~\ref{th:2} at $G^{-1}(p)$ with $q=p+t$. The approximants have $D_\infty\ge t$ and losses tending to $V(t)$.

The upper bound on $\omega_D$ by $V^{-1}$ follows immediately. Every $0<t<V^{-1}(\varepsilon)$ is feasible by \eqref{eq:2}, proving the reverse inequality. For $\varepsilon>0$ equality $D(S)=V^{-1}(\varepsilon)$ would force $\mathcal L(S)>\varepsilon$. At zero loss only $A$ is possible. Finally,
\begin{equation}\label{eq:3}
d(p,p+t)=\int_0^t\frac{s\,ds}{(p+s)(1-p-s)}\ge2t^2
\end{equation}
because the denominator is at most $1/4$. For $t<1/2$, $d(1/2,1/2+t)=-\tfrac12\log(1-4t^2)=2t^2+O(t^4)$ as $t\downarrow0$. Thus $V(t)\sim2t^2$, proving sharpness.
\end{proof}

\paragraph{Relation to classical bounds.} The total variation envelope is the Pinsker–Vajda bound~\cite{Fedotov,Vajda,Reid}. In conventions using the full $L^1$ distance the argument is $2t$. The Kolmogorov–Smirnov large-deviation rate~\cite{Abrahamson} (see~\cite[arXiv version, Theorem 1.1]{Nikitin}) has the same expression because
\[
d(p,p+t)=d(1-p,1-p-t)=d(z+t,z),\qquad z=1-p-t.
\]
Reflection reverses the order of the two probabilities on the line while preserving the KL argument order. The minimization over $z$ thus gives precisely \eqref{eq:2}.

Berend, Harremoës and Kontorovich~\cite[arXiv v8, Theorem 2]{Berend} fix the second argument $Q$ of $D_{\mathrm{KL}}(P\Vert Q)$. For nonatomic $Q$ on the line its continuous distribution function gives every intermediate probability, so their full-range hypothesis holds. With the full variation norm $\|P-Q\|_1=2\sup_E|P(E)-Q(E)|$, put
\[
D^*(v,Q)=\inf\{D_{\mathrm{KL}}(P\Vert Q):\|P-Q\|_1\ge v\}.
\]
For such $Q$ and $0<t<1$ their result gives $D^*(2t,Q)=V(t)$. Theorem~\ref{th:3} fixes the first argument $\mu_A$ instead. The construction in Theorem~\ref{th:2} shows that the same infimum survives the restriction of the second argument to the analytic Abel class. The numerical costs at fixed phase probabilities $p,q$ and the uniform moduli are independent of $b$ and $A$. At a fixed spatial point $x_0$, the probability $G(x_0)$ can of course depend on $A$.

\section{Finite partitions and periodic perturbations}\label{sec:3}

For $n\ge2$ partition $[0,1]$ into $n$ equal bins. The population probabilities for $G_S(X)=\phi(G(X))$ and their entropy are
\[
\pi_j=\phi^{-1}(j/n)-\phi^{-1}((j-1)/n),\quad
 H_n=-\sum_{j=1}^n\pi_j\log\pi_j.
\]
Writing $\Delta_n=\log n-H_n$, we have
\[
0\le\Delta_n=D_{\mathrm{KL}}(\boldsymbol\pi\Vert{\operatorname{Unif}}\{1,\ldots,n\})
 \le\mathcal L(S),\qquad
 D_\infty\le n^{-1}+V^{-1}(\Delta_n)\le n^{-1}+\sqrt{\Delta_n/2}.
\]
The first bound follows by data processing. Grouping the bins at each interior cut gives $d(\phi^{-1}(j/n),j/n)\le\Delta_n$. Reflecting both probabilities if needed and using \eqref{eq:2} bounds their absolute difference by $V^{-1}(\Delta_n)$. Monotonicity between cuts costs at most $1/n$, and an increasing bijection and its inverse have the same uniform distance from the identity.

Even $H_n=\log n$ for one fixed partition cannot force $S=A$. For $0<|\eta|<1$, the lift
\[
\phi(u)=u+\frac{\eta}{2\pi n}\sin(2\pi n u)
\]
fixes every cut. Its loss is independent of the integer frequency $n\ge2$ and equals
\[
\mathcal L=-\log\frac{1+\sqrt{1-\eta^2}}2
 =\eta^2/4+O(\eta^4).
\]
Indeed \eqref{eq:1} averages over $n$ periods. Write $1+\eta\cos\theta=c_\eta|1+\varrho e^{i\theta}|^2$ with $c_\eta=(1+\sqrt{1-\eta^2})/2$ and $\varrho=\eta/(2c_\eta)$. Since $|\varrho|<1$, the power series for $\log(1+\varrho e^{i\theta})$ has zero mean, as does twice its real part.

\section{Divergence and metric stability}\label{sec:4}

On the positive orthant define $\Phi_S(\mathbf p)=\sum_i\int_1^{p_i} S(x)\,dx$. Its Bregman divergence is
\[
B_S(\mathbf p,\mathbf q)=\sum_i\int_{q_i}^{p_i}(S(x)-S(q_i))\,dx.
\]
On the open probability simplex the Hessian form is $h_S(\mathbf p;\mathbf v)=\sum_i S'(p_i)v_i^2$ for $\sum_i v_i=0$. The metric ratio means $h_S/h_A$ at the same point and nonzero tangent vector.

\begin{proposition}\label{th:4}
For probability vectors in any finite open simplex,
\begin{equation}\label{eq:4}
|B_S(\mathbf p,\mathbf q)-B_A(\mathbf p,\mathbf q)|
 \le\|\mathbf p-\mathbf q\|_1 V^{-1}(\mathcal L(S))
 \le\|\mathbf p-\mathbf q\|_1\sqrt{\mathcal L(S)/2}.
\end{equation}
Arbitrarily small loss permits arbitrarily large metric ratios even at the midpoint of the binary simplex.
\end{proposition}
\begin{proof}
Subtraction gives integrands $g(x)-g(q_i)$ with $g=S-A$. Each is bounded in absolute value by $D_{\mathrm{osc}}$, so integration and Theorem~\ref{th:3} give \eqref{eq:4}.

For $0<\delta<1$, put $u_0=G(1/2)$ and integrate the positive mean-one density
\[
w(u)=1-\delta+\delta P_{1-\delta^3}(u-u_0)
\]
from zero to obtain the lift. By \eqref{eq:1}, $\mathcal L(S)\le-\log(1-\delta)\to0$ as $\delta\downarrow0$. At the midpoint both derivative ratios equal
\[
\frac{S'(1/2)}{A'(1/2)}=w(u_0)=1-\delta+\frac{2-\delta^3}{\delta^2}\longrightarrow\infty.
\]
This is also the ratio of the quadratic forms.
\end{proof}

\paragraph{Metric control under regularity.} Suppose $w=\phi'$ ranges over a family with a common modulus of continuity $\rho$ on the circle, where $\rho$ is nondecreasing and $\rho(0+)=0$. By change of variables $\int_0^1|w-1|=2D_{\mathrm{TV}}$. Averaging over an arc of length $a$ centered at any $u$ gives
\[
\|w-1\|_\infty\le\rho(a/2)+2V^{-1}(\mathcal L(S))/a,\qquad 0<a\le1.
\]
First letting the loss tend to zero and then $a$ tend to zero proves uniform convergence of all metric ratios to one, since each ratio is a weighted average of $w(G(p_i))$.

For example, if $w$ is $K$-Lipschitz, put $M=\|w-1\|_\infty$. For $M>0$ we have $K>0$ and $M\le K/2$ since $w$ takes the value one. On an arc of length $M/K$ centered at a maximizer of $|w-1|$, we have $|w-1|\ge M/2$. For $z>0$,
\[
z-1-\log z=\int_{\min\{1,z\}}^{\max\{1,z\}}\frac{|x-1|}{x}\,dx
 \ge\frac{(z-1)^2}{2\max\{1,z\}}.
\]
Using $\int_0^1w=1$ and restricting the nonnegative integrand to the indicated arc gives
\[
\mathcal L(S)=\int_0^1(w-1-\log w)\,du\ge\frac{M^3}{8K(1+M)}.
\]
Suppose $K\,\mathcal L(S)\le1/16$. If $M>1$, then $M^3\le8K\,\mathcal L(S)(1+M)<16K\,\mathcal L(S)M$, contradicting $M^2>1$. Hence $M\le1$, and $1+M\le2$ yields $M\le(16K\,\mathcal L(S))^{1/3}$. The case $M=0$ is immediate. We do not address optimal bounds under a fixed analytic strip norm.

\paragraph{Remark \normalfont(unnormalized weights).} For a positive vector $\mathbf y$, componentwise exponentiation $\mathbf y\mapsto b^{\mathbf y}$ adds the all-ones vector to $\nabla\Phi_S(\mathbf y)$. Hence score differences are unchanged. The change in $B_S(\mathbf p,\mathbf y)$ is independent of the probability vector $\mathbf p$, since the only term in the change involving $\mathbf p$ is $-\sum_i p_i=-1$. Thus minimizing over any fixed feasible subset of the open simplex gives the same minimizers before any normalization of the weights.

\section{Sharpness when the reference varies}\label{sec:5}

Write $\mathcal L_A(S)=D_{\mathrm{KL}}(\mu_A\Vert\mu_S)$ to display the reference. Write $\Delta_m^\circ=\{\mathbf p\in(0,1)^m:\sum_i p_i=1\}$ for the open probability simplex on $m\ge2$ outcomes.

\begin{proposition}\label{th:5}
Fix the base $b$ and allow both $A$ and $S$ to range over admissible coordinates for this base. For every $m\ge2$ and $\varepsilon>0$,
\begin{equation}\label{eq:5}
\sup_{\substack{A,S:\,\mathcal L_A(S)\le\varepsilon\\
 \mathbf p,\mathbf q\in\Delta_m^\circ,\ \mathbf p\ne\mathbf q}}
 \frac{|B_S(\mathbf p,\mathbf q)-B_A(\mathbf p,\mathbf q)|}
      {\|\mathbf p-\mathbf q\|_1}
 =V^{-1}(\varepsilon).
\end{equation}
The supremum is not attained.
\end{proposition}
\begin{proof}
The upper bound follows from \eqref{eq:4}. If $S=A$ the ratio is zero. Otherwise it is bounded by $\operatorname{osc}(S-A)<V^{-1}(\varepsilon)$ by the proof of \eqref{eq:4} and Theorem~\ref{th:3} for the chosen $A$.

For the lower bound first take $m=2$. Fix $0<t<V^{-1}(\varepsilon)$ and take $\alpha$ minimizing \eqref{eq:2}, so $0<\alpha<1-t$. Set $\beta=\alpha+t\in(0,1)$. We construct two laws that differ by a transfer of mass $t$ from near $1/8$ to near $1/2$.

Choose any admissible auxiliary coordinate $A_*$ and write $G_*=1+A_*$ on $[0,1]$. For $c\in\{1/2,1/8\}$ let $\nu_{c,r}$ be the law of $G_*^{-1}(U)$ where $U$ is a random variable with density $P_r(u-G_*(c))$ on $[0,1]$. As $r\uparrow1$ these laws concentrate at $c$, since both centers in the $u$ variable are interior. For $0<\gamma<1$ set
\[
\Pi_{\gamma,r}=\gamma\nu_{1/2,r}+(1-\gamma)\nu_{1/8,r}.
\]
In the $G_*$ variable the mixture density is positive, real analytic, periodic and of mean one. Its integral from zero is a lift as in Lemma~\ref{th:1}. Applying that lemma with reference $A_*$ gives admissible $A_r,S_r$ with laws $\Pi_{\alpha,r},\Pi_{\beta,r}$, respectively. By the log-sum inequality applied to the two mixture components,
\[
\mathcal L_{A_r}(S_r)\le d(\alpha,\beta)=V(t)<\varepsilon.
\]
Thus every approximating pair satisfies the loss constraint.

Take $0<\tau<1/4$, $\mathbf p=(3/4,1/4)$ and $\mathbf q=(1/2-\tau,1/2+\tau)$. With $\sigma_r=\mu_{S_r}-\mu_{A_r}$, the difference of Bregman divergences equals
\[
\int_{[0,1]} f_\tau(s)\,d\sigma_r(s),\qquad
 f_\tau(s)=(3/4-s)\mathbf1_{(1/2-\tau,\,3/4)}(s)
       +(s-1/4)\mathbf1_{(1/4,\,1/2+\tau)}(s).
\]
Indeed the first coordinate integrates $\sigma_r((q_1,x])$ from $q_1$ to $p_1$, and the second integrates $\sigma_r((x,q_2])$ from $p_2$ to $q_2$. Interchanging the integrations yields the two terms, with endpoints immaterial since the laws have densities.

For fixed $\tau$, $f_\tau$ is bounded and equals $1/2$ near $1/2$ and zero near $1/8$. Since $\sigma_r=t(\nu_{1/2,r}-\nu_{1/8,r})$, the integral tends to $t/2$. Dividing by $\|\mathbf p-\mathbf q\|_1=1/2+2\tau$ gives the limiting ratio $t/(1+4\tau)$. Let $\tau\downarrow0$ and then $t\uparrow V^{-1}(\varepsilon)$.

For $m>2$ fix any binary pair of distinct vectors and any feasible coordinates. Multiply each vector by $1-\delta$ and append $m-2$ equal entries $\delta/(m-2)$ to each, where $0<\delta<1$. The appended entries contribute zero to both divergences. By continuity the ratio tends to the binary ratio as $\delta\downarrow0$. This proves \eqref{eq:5} for each $m$ and hence also for the supremum over all finite simplices.
\end{proof}

Consequently the coefficient one in \eqref{eq:4} is optimal among bounds valid for all references, also for the square-root estimate since $V(t)\sim2t^2$. This argument varies $A_r$ with $r$ and does not determine the optimal bound for a prescribed reference such as the Kneser coordinate. Section~\ref{sec:6} gives the leading term at small loss and proves a strict improvement at every positive budget.

\section{Bregman divergence at a fixed reference}\label{sec:6}

Fix $A$ and put $\mu=\mu_A$. For $\varepsilon\ge0$ define
\[
R_A(\varepsilon)=
 \sup_{\substack{S:\,\mathcal L_A(S)\le\varepsilon,\ m\ge2\\
 \mathbf p,\mathbf q\in\Delta_m^\circ,\ \mathbf p\ne\mathbf q}}
 \frac{|B_S(\mathbf p,\mathbf q)-B_A(\mathbf p,\mathbf q)|}
      {\|\mathbf p-\mathbf q\|_1}.
\]
Here $m$ ranges over integers and $S$ over admissible coordinates. Only $S=A$ is feasible at zero loss, so $R_A(0)=0$.

For distinct $\mathbf p,\mathbf q\in\Delta_m^\circ$ write $I_i$ for the open interval between $p_i$ and $q_i$ (empty for equal endpoints). Define
\[
T_{\mathbf p,\mathbf q}(s)=
 \frac{\sum_{i=1}^m |p_i-s|\mathbf 1_{I_i}(s)}
      {\|\mathbf p-\mathbf q\|_1},
 \qquad C(A)=2\sup_{m,\mathbf p\ne\mathbf q}
 \operatorname{sd}_{\mu}(T_{\mathbf p,\mathbf q}),
\]
where $\operatorname{sd}_\mu$ and $\mathbb E_\mu$ denote standard deviation and expectation under $\mu$, respectively. Writing $T=T_{\mathbf p,\mathbf q}$, we have $0\le T\le1$. Interchanging the integrations as in Proposition~\ref{th:5}, separately for each coordinate, gives
\begin{equation}\label{eq:6}
\frac{B_S(\mathbf p,\mathbf q)-B_A(\mathbf p,\mathbf q)}
      {\|\mathbf p-\mathbf q\|_1}
 =\int T\,d(\mu_S-\mu).
\end{equation}

\begin{theorem}\label{th:6}
For every admissible reference $A$, we have $0<C(A)<1$ and
\begin{equation}\label{eq:7}
\left|R_A(\varepsilon)-C(A)\sqrt{\varepsilon/2}\right|
 \le\varepsilon\qquad(\varepsilon\ge0).
\end{equation}
In particular the leading coefficient is strictly smaller than the coefficient in the bound valid for all references. The same conclusions hold if both suprema defining $R_A$ and $C(A)$ are restricted to any one $m\ge2$.
\end{theorem}
\begin{proof}
First fix $T$. Write $Z=T-\int T\,d\mu$, $\sigma^2=\int Z^2\,d\mu$ and $\xi=\sqrt{2\varepsilon}$. We show that the supremum of the absolute value in \eqref{eq:6} over admissible $S$ with $\mathcal L_A(S)\le\varepsilon$ lies between $\xi\sigma-\varepsilon$ and $\xi\sigma+\varepsilon$. Since the vectors are distinct and interior, $T$ is positive on some interval and vanishes near zero. The density of $\mu$ is positive, so $\sigma>0$. The zero-budget case is immediate. Take $\varepsilon>0$.

For $|y|\le k<1$ the logarithm series yields
\begin{equation}\label{eq:8}
-\log(1-y)\le y+\frac{y^2}{2(1-k)}.
\end{equation}
Indeed the terms of order at least two are bounded in absolute sum by the geometric majorant on the right. For the upper bound set $w=d\mu_S/d\mu$. For either $Y=Z$ or $Y=-Z$, Jensen's inequality gives
\[
-\mathcal L_A(S)+\int\log(1-kY)\,d\mu
 =\int\log\bigl(w(1-kY)\bigr)\,d\mu
 \le\log\left(1-k\int Y\,d\mu_S\right)
 \le-k\int Y\,d\mu_S .
\]
Since $|Y|\le1$ and $\int Y\,d\mu=0$, \eqref{eq:8} with $k=\xi/(\sigma+\xi)$ gives
\[
\left|\int Z\,d\mu_S\right|
 \le\frac{\varepsilon}{k}+\frac{k\sigma^2}{2(1-k)}
 =\xi\sigma+\varepsilon.
\]

For the lower bound choose $k\in(0,1)$ satisfying $k^2\sigma^2=\xi^2(1-k)$. On the unit circle convolve $Z\circ G^{-1}$ with $P_r$ and denote the result by $H_r$. Set $Z_r=H_r\circ G$ on $[0,1]$. Because $G$ sends $\mu$ to the uniform law, these functions have mean zero, $|Z_r|\le1$, and $\int Z_r^2\,d\mu\le\sigma^2$ by Jensen's inequality for the convolution. Moreover $Z_r\to Z$ in $L^2(\mu)$ as $r\uparrow1$.

Integrating the positive periodic analytic density $1+kH_r$ from zero gives a lift. Lemma~\ref{th:1} supplies an admissible $S_r$ with $d\mu_{S_r}/d\mu=1+kZ_r$. Applying \eqref{eq:8} with $y=-kZ_r$ gives
\[
\mathcal L_A(S_r)\le\frac{k^2\sigma^2}{2(1-k)}=\varepsilon.
\]
For these candidates the signed expression in \eqref{eq:6} tends to
\[
\lim_{r\uparrow1} k\int Z Z_r\,d\mu
 = k\sigma^2
 = \xi\sqrt{\sigma^2+\xi^2/4}-\xi^2/2
 \ge \xi\sigma-\varepsilon .
\]
The error bounds are uniform in $A$, $T$ and $m$. Taking suprema proves \eqref{eq:7}.

To prove strictness, for $u,v\in[0,1]$ let $J_{u,v}$ be the open interval between them and put
\[
F_{u,v}(s)=\frac{|u-s|}{|u-v|}\mathbf 1_{J_{u,v}}(s)
 \quad(u\ne v),\qquad F_{u,u}=0.
\]
Each $T$ is a convex combination of $F_{p_i,q_i}$ with weights $|p_i-q_i|/\|\mathbf p-\mathbf q\|_1$. The triangle inequality after centering bounds its standard deviation by the largest component standard deviation. The map $(u,v)\mapsto F_{u,v}$ is continuous into $L^2(\mu)$ by dominated convergence off the diagonal and the bound $\|F_{u,v}\|_2^2\le\mu(J_{u,v})$ at the diagonal. Thus the maximum component standard deviation on the closed square exists. For $0\le F\le1$,
\[
\operatorname{Var}_\mu(F)
 =(\mathbb E_\mu F)(1-\mathbb E_\mu F)-\mathbb E_\mu[F(1-F)]\le1/4.
\]
Off the diagonal $F_{u,v}$ takes intermediate values on an interval of positive $\mu$-measure, so the inequality is strict. On the diagonal the variance is zero. Compactness now gives $C(A)<1$. Positivity of $C(A)$ follows from the positive variance established at the start of the proof.
\end{proof}

\begin{corollary}[strict improvement at every budget]\label{th:7}
For every fixed admissible $A$ and every $\varepsilon>0$,
\[
R_A(\varepsilon)<V^{-1}(\varepsilon)=\sup_{\widetilde A}R_{\widetilde A}(\varepsilon).
\]
Moreover $\sup_{\widetilde A} C(\widetilde A)=1$. Both suprema range over all admissible reference coordinates $\widetilde A$ at the same base $b$.
\end{corollary}
\begin{proof}
Put $t=V^{-1}(\varepsilon)$. For any Borel event $E$ set $p=\mu(E)$ and $q=\mu_S(E)$. If $\mathcal L_A(S)\le\varepsilon$, binary data processing gives $d(p,q)\le\varepsilon$, with the usual lower semicontinuous extension to the closed square. In particular $d(0,q)=-\log(1-q)$, with value $+\infty$ at $q=1$. We always have $|q-p|\le t$ by Theorem~\ref{th:3}.

There is a uniform improvement for events of small reference probability. Indeed, the left endpoint is strictly suboptimal in \eqref{eq:2}, as shown by the negative derivative near zero in the proof of Theorem~\ref{th:3}. Hence
\[
\varepsilon=V(t)<-\log(1-t),\qquad 1-e^{-\varepsilon}<t.
\]
Choose $t_0$ strictly between $1-e^{-\varepsilon}$ and $t$. There exists $\delta>0$ such that $p\le\delta$ implies $|q-p|\le t_0$ for all feasible pairs. Otherwise there would be feasible pairs $(p_j,q_j)$ with $p_j\to0$ and $|q_j-p_j|>t_0$. Once $p_j<t_0$, the inequality $q_j<p_j-t_0$ is impossible because $q_j\ge0$. Thus $q_j>p_j+t_0$ eventually. Passing to a subsequence gives $q_j\to q_*\ge t_0$. Lower semicontinuity would give $-\log(1-q_*)\le\varepsilon$, a contradiction.

Now let $F=F_{u,v}$ as in Theorem~\ref{th:6} and $\Lambda=\max_{[0,1]}A'$. If $u=v$, then $F=0$ and the integral below vanishes. For $u\ne v$, the set $\{F>c\}$ has length at most $(1-c)|u-v|\le1-c$ for $0<c<1$. With $\ell=\min\{1,\delta/\Lambda\}>0$, its reference probability is at most $\delta$ whenever $1-\ell<c<1$. Integrating over the level sets gives
\[
\left|\int F\,d(\mu_S-\mu)\right|
 \le\int_0^1\left|\mu_S(F>c)-\mu(F>c)\right|\,dc
 \le (1-\ell)t+\ell t_0<t .
\]
The bound is independent of $u,v,S$ and the dimension. It therefore passes to every convex combination $T$ in \eqref{eq:6} and to the supremum defining $R_A$.

Proposition~\ref{th:5} gives the equality after taking the supremum over references. Since \eqref{eq:7} is uniform in $A$, it follows that
\[
\left|V^{-1}(\varepsilon)-\sqrt{\varepsilon/2}\,\sup_{\widetilde A} C(\widetilde A)\right|
 \le\varepsilon.
\]
Divide by $\sqrt{\varepsilon/2}$ and let $\varepsilon\downarrow0$, using $V(t)\sim2t^2$.
\end{proof}

The same argument applies when the number of outcomes is fixed at any $m\ge2$. We do not give a closed form for $R_A(\varepsilon)$ at general positive budgets.

\paragraph{Distribution-dependent bounds.} Ordentlich and Weinberger~\cite{Ordentlich} determine the best coefficient $c(P)$ in $D_{\mathrm{KL}}(Q\Vert P)\ge c(P)\|Q-P\|_1^2$ with the second argument fixed. For a nonatomic law $P$ on the line, $c(P)=1/2$. Indeed, with the full $L^1$ distance used in~\cite{Berend}, the identity $D^*(2t,P)=V(t)$ from Section~\ref{sec:2} gives
\[
c(P)=\inf_{0<t<1}\frac{V(t)}{4t^2}=\frac12.
\]
For the first equality, finite divergence implies $Q\ll P$, excluding mutual singularity. Thus every such $Q\ne P$ has $\|Q-P\|_1=2t$ for some $0<t<1$, and conversely a sequence approaching $D^*(2t,P)$ has distances at least $2t$. The second equality follows from $V(t)\ge2t^2$ by \eqref{eq:3} and from $V(t)\sim2t^2$ as $t\downarrow0$.

Here we fix the first argument $\mu_A$. For total variation, Theorem~\ref{th:3} gives the same sharp envelope for every admissible reference. For the change in Bregman divergence per unit of $\ell^1$ distance, Corollary~\ref{th:7} gives a strictly smaller bound for each fixed reference than the sharp bound over all references.

\paragraph{Relation to information inequalities.} Standard deviations govern the leading change of expectations in linearized information bounds~\cite{Dupuis,Katsoulakis} and in divergence-based robust optimization~\cite{Duchi}. The usual comparison in~\cite{Dupuis,Katsoulakis} puts the perturbed law first in the relative entropy. The empirical-likelihood case of~\cite{Duchi} puts the baseline first, as here. For the empirical law $\widehat P_n$ and a reweighting $P$, the generator $f(z)=-2\log z+2z-2$ gives
\[
D_f(P\Vert\widehat P_n)=2D_{\mathrm{KL}}(\widehat P_n\Vert P).
\]
Thus the radius $\rho/n$ in~\cite{Duchi}, where $n$ is the sample size, corresponds to $2\varepsilon$ here, and the leading term has the same form $\sqrt{2\varepsilon}\,\operatorname{sd}$. Theorem~\ref{th:6} gives an explicit error uniform over references, observables in \eqref{eq:6} and dimensions. Its lower bound uses only global analytic Abel coordinates.

\section*{AI use disclosure}
\addcontentsline{toc}{section}{AI use disclosure}
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to develop and check the mathematical arguments, investigate prior work, draft and revise the manuscript, and prepare and verify the LaTeX source and PDF. Claude Opus 5.6 provided AI review of successive drafts, checked the typeset manuscript and identified relevant literature. It contributed proof outlines for the oscillation and total variation extensions and the inverse modulus in Theorem~\ref{th:3}, the improved bound in Proposition~\ref{th:4}, the Lipschitz estimate, the construction in Proposition~\ref{th:5} and the small-loss coefficient in Theorem~\ref{th:6}. It also proposed Corollary~\ref{th:7} with an alternative proof outline. ChatGPT developed the final proofs, including the explicit error estimate in Theorem~\ref{th:6} and the level-set argument in Corollary~\ref{th:7}.

\end{document}